\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.12in,textheight=8.78in,headheight=15pt,headsep=19pt,footskip=29pt,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{fancyhdr,xcolor}
\definecolor{ink}{RGB}{21,62,86}
\definecolor{tone}{RGB}{71,83,94}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,filecolor=ink,
 pdftitle={Projection dimensions on curves and the refined slope theorem},
 pdfauthor={Apollo Huang},pdfsubject={Mathematics preprint. See the research process and verification statement for AI contributions.},bookmarksnumbered=true]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\EE}{\mathcal{E}}

\newcommand{\Exp}{\mathbb{E}}

\newcommand{\spann}{\operatorname{span}}

\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}

\newcommand{\RelatedID}{2612.12989v2}
\newcommand{\PairLink}[1]{\href{https://hexagonmath.org/\RelatedID}{#1}}
\begin{document}
\thispagestyle{plain}

\begin{center}
{\LARGE\bfseries Projection dimensions on curves\\[4pt]and the refined slope theorem\par}
\vspace{.45em}
\begingroup
\renewcommand{\thefootnote}{\fnsymbol{footnote}}
{\large Apollo Huang\footnote{%
\href{mailto:apollo@gradprop.org}{apollo@gradprop.org}}\par}
\endgroup
\end{center}
\vspace{.15em}
\begin{abstract}
For a tensor image on an integral Pl\"ucker curve over any field, we
compare the minimum dimension retained by a rank-$i$ projection with
the sum of the $i$ smallest ordered sums of normalized strong slopes.
The error is $O(i)$ plus the dimension missing from the full section
space. With rank $r\ge2$ and Pl\"ucker degree $\Delta$, we bound
that loss by $2e\Delta\, n^{\Delta^2+\Delta-2}(r-1)^n$. This gives a Gaussian correction at fixed
rank fractions and an exponential boundary for smaller fractions.
A sparse family exhibits the sharp rank threshold for bounded error
per output. A nonsplit example on a regular cubic has $w_3(n)=9n+3$
for $n\ge2$, separating ordinary and strong slope predictions.
\end{abstract}

\begin{quotation}
\small\noindent\textbf{Version 2. Revision of \href{https://hexagonmath.org/2701.00026v1}{Hexagon 2701.00026v1}.} Apollo Huang directed the research and read the original results.
AI systems generated most of the text and substantial parts of the proofs.
Huang checked some parts of v1. The additions await human review. See \hyperref[sec:methods]{Research process and verification}.

\smallskip\noindent\textit{Related preprint.} \PairLink{Projection dimensions of tensor powers over field extensions}.
\end{quotation}

\section{The comparison}
Fix a field extension $F/k$ and $\pi:F^m\twoheadrightarrow F^r$ with $r\ge2$.
For $n\ge1$ put $M=r^n$ and
\[
 R_n=\pi^{\otimes_F n}(k^{m^n}),\qquad
 w_i(n)=\min_{P:F^M\twoheadrightarrow F^i}\dim_k P R_n,
 \qquad 1\le i\le M .
\]
Thus $R_n$ is the $k$-span of the ordered tensor products of columns.
The minimum is over surjective $F$-linear maps $P$. Suppose the reduced Zariski closure $Y$
of the quotient point over $k$ is a curve in the Grassmannian.
It is integral. Write $\EE$ for the tautological quotient restricted
to $Y$, $\Delta=\deg_k\det\EE>0$, $\nu:X\to Y$ for the normalization
and $B=\nu^*\EE$. The degree is positive because $\det\EE$ is the
restriction of the very ample Pl\"ucker line bundle to a curve. Define
\[
 \EE_n=\EE^{\otimes n},\qquad
 \delta_n=h^0(Y,\EE_n)-\dim_k R_n .
\]
Section~\ref{sec:field} identifies $R_n$ with a subspace of these
sections. We call $\delta_n$ the missing dimension.

Let $\lambda_1,\ldots,\lambda_r$ be the normalized strong slopes
of $B$ (Section~\ref{sec:descent}), repeated according to rank.
Over an algebraically closed field they are the Harder--Narasimhan
slopes in characteristic zero. In positive characteristic take
the slopes after a Frobenius pullback with strongly semistable
factors and divide by its degree. Sort all length-$n$ ordered sums
$\lambda_{a_1}+\cdots+\lambda_{a_n}$, $1\le a_j\le r$, as
$s_{1,n}\le\cdots\le s_{M,n}$. Put
\[
 S_i(n)=\sum_{j=1}^i s_{j,n},\quad
 \mu=\frac1r\sum_u\lambda_u=\frac{\Delta}{r},\quad
 \sigma^2=\frac1r\sum_u(\lambda_u-\mu)^2 .
\]

\begin{theorem}[Refined slope comparison]\label{thm:slope}
For a constant $C$ independent of $n,i$,
\begin{equation}\label{eq:refined}
 S_i(n)-Ci-\delta_n\le w_i(n)\le S_i(n)+Ci.
\end{equation}
For each $n$ one ordered basis of the generic dual space realizes
the upper bound simultaneously at all ranks by its initial segments.
\end{theorem}

Theorem~\ref{thm:slope} does not require an estimate of $\delta_n$.
Proposition~\ref{prop:missing} gives a direct bound, valid for every
$n\ge1$,
\begin{equation}\label{eq:missing}
 \delta_n\le C_\delta n^A(r-1)^n,\qquad
 A=\Delta^2+\Delta-2,\quad C_\delta=2e\Delta .
\end{equation}
This exponent is a uniform upper bound for fixed degree. The proof
uses varying line quotients to generate sections on the fibres of
a pencil. Sections~\ref{sec:sparse}--\ref{sec:threshold} show why
no exponent depending only on $r$ suffices, even for the rank
threshold itself.

It follows that $w_i(n)/i=S_i(n)/i+O(1)$ for
$i\ge n^A(r-1)^n$, in particular eventually for
$i\ge\beta^n$ with fixed $r-1<\beta\le r$. The exponential base
is optimal in the worst case over presentations. Some systems satisfy
the same comparison at every rank.

\begin{corollary}[The central profile]\label{cor:clt}
Let $\phi$ and $\Phi$ be the standard normal density and distribution
function. For $\alpha=i/M$ put $L(\alpha)=\phi(\Phi^{-1}(\alpha))$
with $L(0)=L(1)=0$. Uniformly for $1\le i\le M$,
\begin{equation}\label{eq:profile}
 \frac{w_i(n)}M=\alpha n\mu-\sigma\sqrt n\,L(\alpha)+O(1).
\end{equation}
Consequently for any fixed $\epsilon>0$ and $\alpha\ge\epsilon$,
\begin{equation}\label{eq:gauss}
 \frac{w_i(n)}i=n\mu-\sigma\sqrt n\,
 \frac{L(\alpha)}{\alpha}+O_\epsilon(1).
\end{equation}
\end{corollary}

At half rank the coefficient of $\sqrt n$ in the deficit per output
is $\sigma\sqrt{2/\pi}$, with rounding of $M/2$ harmless. Thus equal
normalized slopes give a bounded error there. Unequal slopes force
a square-root term at every fixed interior fraction. The uniform
statement \eqref{eq:profile} is normalized by $M$. Dividing its
error by a vanishing fraction would lose control. Section~\ref{sec:tails}
treats smaller fractions and Section~\ref{sec:counter} locates the
obstruction to a universal extension.

\subsection*{Prior work and the role of rank}
Chen \cite{Chen} relates filtrations, probability measures and
polygons. Codogni--Patakfalvi \cite[Theorem 5.11]{CP} and Grieve
\cite[Theorem 1.5]{Grieve} use probability for tensor filtrations.
For a filtration associated to a linear code see Randriambololona
\cite{Rand}. Our dimensions involve a minimum over quotients
linear over a second field.

Chen \cite{Chen18} compares successive minima and slopes of
Hermitian vector bundles on arithmetic curves. Over a finite field,
Bost--Paulin \cite[Th\'eor\`emes 1, 2, 9 and 12]{BP} study normed
lattices and obtain a decomposition away from a chosen place.
Their explicit comparison in Th\'eor\`eme 12 includes a term
$\binom{N}{2}(4g+3d_x-3)/d_x$ for rank $N$, genus $g$ and
place degree $d_x$. It vanishes for $g=0,d_x=1$ but in general
depends quadratically on $N$. Such a bound would grow with $N=r^n$.
We need only generic independence. Lemma~\ref{lem:line} obtains
it with a rank-independent error by pushing sections down a fixed,
possibly inseparable cover. We then bound the images of a prescribed
space of sections in both directions.

\subsection{The field of the quotient point}\label{sec:field}
For completeness we give the reduction of \cite[Section 1]{Main}.
Choose pivot columns and change the output basis so that
$\pi=[I_r\mid C_{\pi}]$. This preserves the minima by transporting
quotients. The entries of $C_\pi$ are affine Grassmannian
coordinates generating $K=k(Y)$ over $k$. In this frame the
generating sections of $\EE$ evaluate to the columns of $\pi$.
Evaluation of sections of a vector bundle at the generic point is
injective because $Y$ is integral. Thus the products span a copy
of $R_n$ in $H^0(Y,\EE_n)$, with generic values in $K^M$.

If $L\subset F^M$ has codimension $i$, the dimension of
$L\cap K^M$ over $K$ is at most $M-i$, since independence over $K$
survives scalar extension. Enlarge this intersection to a
$K$-subspace of dimension $M-i$. Its intersection with $R_n$
can only grow, so the quotient dimension can only decrease.
Conversely a $K$-kernel extends to $F$ without changing its
intersection with $R_n$. We may hence take all projections over
$K$ and extend any flag so obtained to $F$.

\section{Normalized strong slopes over the ground field}\label{sec:descent}
The normalization $X$ is a regular projective integral curve over $k$.
It need not be smooth over $k$. Degrees on $X$ use dimensions over
$k$, even when the constant field is larger. For a bundle its slope
is the degree of its determinant divided by its rank. A semistable
bundle has no subbundle of greater slope. We impose strong semistability on the smooth geometric curve
used below. In positive characteristic this means semistability
after every iterated Frobenius pullback. We use the
Harder--Narasimhan filtration, abbreviated HN, with decreasing
semistable quotient slopes. The minimum and maximum refer to those
quotients.

\subsection{One finite cover for all tensor powers}\label{sec:cover}
Choose a finite extension $k'/k$, a smooth geometrically integral
projective curve $X'$ over $k'$ and a finite dominant $k$-morphism
$f:X'\to X$ such that the geometric HN factors of
$f^*B$ are strongly semistable. In characteristic zero we use
\emph{strong} to mean ordinary semistability. We take
$g'=h^1(X',\OO_{X'})$ over $k'$, and minimum slopes on $X'$
refer to the HN filtration over $k'$. These values agree with
their geometric counterparts. Indeed on a smooth geometrically
integral curve HN filtrations commute with extension of the
ground field \cite[Theorem 1.3.7]{HL}, since the reduced Hilbert
polynomial orders bundles by slope. This applies to extensions of
constants, including purely inseparable ones. Frobenius pullback
requires a separate argument.

Over $\bar k$ take the normalization
of the reduction of an irreducible component of $X_{\bar k}$ dominating
$X$. One exists by taking a point over the generic point. This gives
a finite morphism to $X_{\bar k}$ from a projective curve, smooth
because a normal curve over a perfect field is smooth.
In characteristic $p>0$, Langer's theorem
\cite[Theorem 2.7]{Lang} gives an iterate of Frobenius on this
smooth curve for which the pulled-back bundle has strongly
semistable HN factors. To keep the map $\bar k$-linear, use the
relative $p^e$-Frobenius from the inverse Frobenius twist of the
curve to the curve. Under the field automorphism of $\bar k$ the
resulting bundle is the field twist of the absolute pullback, so
the required property is unchanged. Only the curve and the map
need to descend. Choose equations for the curve in projective space and for the
graph inside its product with $X_{\bar k}$. They have coefficients
in a finite extension $k'/k$. The resulting projective curve $X'$
is smooth and geometrically integral, as may be checked over $\bar k$.
The first projection of the descended graph is an isomorphism
and the second is finite by faithfully flat descent. Thus we have
a finite map to $X_{k'}$. Its composite $f$ with $X_{k'}\to X$
is dominant since the original component was chosen over the
generic point of $X$. No dominance over all of $X_{\bar k}$ is
needed. The base-change theorem above gives the HN filtration over $k'$.

Write $q=[k'(X'):K]$, $e_0=[k':k]$ and $\gamma=q/e_0$.
Both degrees are full degrees, including any inseparable part.
For a line bundle $\mathcal L$ on $X$,
\[
 \deg_{k'} f^*\mathcal L=\gamma\deg_k\mathcal L .
\]
Indeed degrees over $k$ multiply by $q$ under finite pullback
\cite[Tag 0AYZ]{Stacks} and changing from $k$ to $k'$ on $X'$
divides Euler characteristics by $e_0$. The same degree formula for
$\nu$ has factor one. Define the normalized strong slopes $\lambda_l$ to be the geometric
HN slopes of $f^*B$ divided by $\gamma$, repeated by rank.
Their mean is $\Delta/r$. They are nonnegative since the last
quotient is globally generated. At least one is positive.

The geometric HN slopes of $f^*(B^{\otimes n})$ are exactly
$\gamma s_{l,n}$. Indeed, filter the tensor power by the sum of
the factor slopes, grouping equal weights. The subbundles are
sums of products of filtration steps of weight at least the given
level. At each weight the direct sum of the tensor products of factors
maps canonically to the graded quotient. Changing a lift introduces
a term of strictly higher weight. Local splittings show that this
map is an isomorphism. Such tensor
products are semistable by \cite{RR} in characteristic zero and
strongly semistable by \cite[Theorem 6.1]{Lang} in positive
characteristic. Equal-slope direct sums remain semistable, so this
is the HN filtration. Dualizing reverses and negates the
slopes. The same fixed cover works for every $n$.

\subsection{Independent line maps}
Fix a closed point $x$ on $X$ of degree $d_x=[k(x):k]$.
Generic independence of maps from lines means that their images
in the generic fibre are independent one-dimensional $K$-spaces.
We view $\OO_X(u x)$ inside the constant sheaf of rational functions,
so all these lines have the same generic trivialization.

\begin{lemma}\label{lem:line}
For any rank-$N$ bundle $V$ on $X$ let $t_1\ge\cdots\ge t_N$
be the HN slopes of $f^*V$ divided by $\gamma$. There are
generically independent maps
\[
 \OO_X(u_j x)\longrightarrow V,\qquad
 t_j-C_0\le u_jd_x\le t_j,\quad 1\le j\le N,
\]
where $C_0$ depends only on the cover and $x$, independently of
$V$ and $N$.
\end{lemma}
\begin{proof}
The sheaf $f_*\OO_{X'}$ is torsion-free of rank $q$, hence locally
free on the regular curve $X$. Fix an injection
$f_*\OO_{X'}\hookrightarrow\OO_X(hx)^{\oplus q}$ for some
$h\ge0$ by choosing generically independent sections of its dual
after a large twist. Choose an integer $H\ge1$ with
$(H-1)\gamma d_x>2g'-2$.

Fix $j$, put $t=t_j$ and $\ell=\lfloor t/d_x\rfloor-H$.
Let $W\subseteq f^*V$ be the HN prefix of slopes at least
$\gamma t$, of rank $m'\ge j$. Then
\[
 \mu_{\min}\big(W(-(\ell+1)f^*x)\big)
 \ge\gamma(t-(\ell+1)d_x)\ge\gamma(H-1)d_x>2g'-2 .
\]
Its first cohomology vanishes by duality, since the bundle admits
no nonzero map to the canonical line. Thus sections of
$W(-\ell f^*x)$ surject onto its restriction to the whole
scheme-theoretic fibre $f^*x$, including any nilpotents.
By finite pushforward and Nakayama's lemma the global sections
of $(f_*W)(-\ell x)$ generate it at $x$, hence generically.
Its rank is $qm'$.

By the projection formula it injects into
$V((h-\ell)x)^{\oplus q}$. If the components of its sections
spanned a $v$-dimensional space generically, their tuples would
span at most $qv$ dimensions. Thus $v\ge m'\ge j$.
The $j-1$ previously chosen vectors span only $j-1$ dimensions.
Some component therefore lies outside that span. It gives the
next map with $u_j=\lfloor t_j/d_x\rfloor-H-h$. This proves the
bounds with $C_0=(H+h+1)d_x$. Strong semistability is unnecessary
for this lemma.
\end{proof}

\begin{remark}[Independence of the cover]\label{rmk:canonical}
For two covers satisfying Section~\ref{sec:cover} let $C_0,C'_0$
be their respective constants for the same $x$. Apply
Lemma~\ref{lem:line} to $B^{\otimes n}$ for the first cover and
pull the first $j$ maps in decreasing order to the second.
Each lands in the second HN prefix of normalized slopes at least
$t_j-C_0$, since a higher-degree line has no nonzero map to
the lower-slope quotient. Generic independence forces that prefix
to have rank at least $j$. Reverse the roles using $C'_0$.
The two sorted lists of normalized sums thus differ termwise by
at most $C_*=\max(C_0,C'_0)$, independent of $n$. For each real
$z$, the ratio of the two sums $\sum_j e^{z s_{j,n}}$ lies between
$e^{-C_*|z|}$ and $e^{C_*|z|}$. Taking $n$th roots and letting $n$ grow gives identical
$\sum_u e^{z\lambda_u}$ by the tensor formula. Finite exponential
sums determine their exponents with multiplicity, by removing the
largest exponent in turn.
\end{remark}

\subsection{A regular curve that is not smooth}\label{sec:nonsmooth}
Ordinary slopes on $X$ can differ from the normalized strong
slopes. On a smooth curve over an algebraically closed field, a
semistable bundle that loses semistability under Frobenius has positive
normalized slope variance. A destabilizing subbundle remains destabilizing
after further pullbacks. There is also a distinction caused by the
ground field.

Take $k=\mathbb F_3(s)$ and let $X$ be the plane cubic with affine
equation $y^2=z^3-s$. Its only geometrically singular point lies
over the closed point $(y,z^3-s)$, whose maximal ideal is generated
by $y$ since $z^3-s=y^2$. This local ring is regular. The rational
point $P_\infty$ at infinity is smooth. The curve is geometrically
integral and has arithmetic genus one by the plane genus formula.
Let $k'=k(c)$ with $c^3=s$. The normalization after base change
is $\mathbf P^1_{k'}$, with $z=c+t^2$, $y=t^3$. Indeed
$t=y/(z-c)$ and $t$ is integral on the affine chart. The composite
cover has $q=e_0=3$ by geometric integrality, so $\gamma=1$.

Riemann--Roch gives $h^1(X,\OO_X(-P_\infty))=1$.
Choose a nonzero extension class, giving a nonsplit sequence
\[
 0\to\OO_X\to V\to\OO_X(P_\infty)\to0 .
\]
Any line subbundle of degree at least one would map nontrivially
to $\OO_X(P_\infty)$ and hence isomorphically, splitting the extension.
Thus $V$ is stable of slope $1/2$. On the cover the extension
splits since $H^1(\mathbf P^1,\OO(-1))=0$. Its normalized strong
slopes are $0,1$.

Section~\ref{sec:seven} gives a seven-column presentation of
$V(3P_\infty)$ whose Pl\"ucker curve is $X$. We will compute
$w_3(n)$ exactly for it. The two slope lists after twisting are
$(7/2,7/2)$ and $(3,4)$ respectively.

\section{From slopes to images of sections}\label{sec:image}
Write $V_n=B^{\otimes n}$ and let $\xi$ be the generic point of $Y$.
A rank-$i$ quotient at the generic point is a $K$-linear surjection
$(\EE_n)_\xi\simeq K^M\to K^i$. We always evaluate sections
at $\xi$ before applying the map. No genericity condition is imposed
on its coefficients.

Choose a fixed effective divisor $Z$ on $X$ with
$\nu_*\OO_X(-Z)\subseteq\OO_Y$. For instance the conductor ideal
is a nonzero ideal on the normalization, invertible on the regular
curve $X$. Tensoring and using the projection formula gives
\begin{equation}\label{eq:conductor}
 \nu_*(V_n(-Z))\subseteq\EE_n\subseteq\nu_*V_n,
\end{equation}
with both quotients supported at finitely many points. This step
keeps the normalization loss proportional to $i$ in the projected
comparison, even when the number of added sections is of order $M$.

\begin{proposition}\label{prop:full}
Let $m_i(n)=\min_P\dim_k P H^0(Y,\EE_n)$ over rank-$i$ quotients at $\xi$. Then $|m_i(n)-S_i(n)|\le C i$.
The upper estimate holds for one flag at all ranks.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:line} to $V_n$, reindexing in increasing
order. It gives generic basis vectors $v_j$ and lines with
$u_jd_x\in[s_{j,n}-C_0,s_{j,n}]$. After subtracting $Z$, sections
of these lines give subspaces in $H^0(Y,\EE_n)$ by
\eqref{eq:conductor}. For each line, Riemann--Roch and $h^0=\chi+h^1\ge\chi$ give
\[
 h^0(X,\OO_X(u_j x-Z))\ge u_jd_x-\deg_k Z+\chi_k(\OO_X)\ \ge\ s_{j,n}-C_1
\]
where $C_1=C_0+\deg_k Z-\chi_k(\OO_X)$ is independent of $n,j$.
Under any projection, $i$ of the $Pv_j$ are
independent over $K$. The corresponding scalar spaces contribute
a direct sum over $k$, giving the lower bound.

For the upper bound apply the lemma independently to $V_n^\vee$.
Its decreasing normalized slopes are $-s_{j,n}$. The dual maps
give a basis of generic rows
\[
 V_n\longrightarrow\OO_X(u'_j x),\qquad
 s_{j,n}\le u'_jd_x\le s_{j,n}+C_0 .
\]
Each row on $H^0(Y,\EE_n)$ factors through a space of
dimension at most $u'_jd_x+h^0(X,\OO_X)$, by adding one point
divisor at a time and using $u'_j\ge0$. Take the first $i$ rows.
Thus $C=\max\{C_1,C_0+h^0(X,\OO_X)\}$ works for both bounds.
No surjectivity assumption for sections of a quotient is needed.
On $\mathbf P^1$ with a split, globally generated bundle one may use
the summands themselves in both arguments, giving $S_i(n)+i$ for
the full-section minimum when $Y=X=\mathbf P^1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:slope}]
For each $P$ the loss in image dimension on restricting from all
sections to $R_n$ is between zero and $\delta_n$, since the
quotient of the images is a quotient of $H^0(Y,\EE_n)/R_n$.
Consequently $m_i(n)-\delta_n\le w_i(n)\le m_i(n)$. Apply
Proposition~\ref{prop:full}, keeping the same upper flag.
\end{proof}

\begingroup
\setlength{\parskip}{.7pt plus .4pt}
\setlength{\abovedisplayskip}{7pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 1pt minus 2pt}
\subsection*{A direct bound for the missing sections}
Here $L=\det\EE$, $d=\deg_k L=\Delta$ and $V=k^m$. For subspaces of
sections of line bundles, products denote the span of all products.
The key is to use a different quotient $\EE\to L$ in each tensor slot.

\begin{proposition}[Effective bound on a curve]\label{prop:missing}
Let $N=d^2+d-1$. For every $n\ge1$,
\begin{equation}\label{eq:effective}
 \delta_n\le
 \sum_{s=0}^{\min(n,N-1)}\binom ns(r-1)^{n-s}h^0(Y,L^s)
 \le 2e d\, n^{N-1}(r-1)^n .
\end{equation}
Here $e=\exp(1)$. No geometric reducedness or smoothness is required.
\end{proposition}

\begin{proof}
If $k$ is finite, first extend it to $k(u)$ with $u$ transcendental.
The curve stays integral by polynomial extension and localization.
The dimensions of the section spaces are preserved by flat base
change \cite[Tag 02KH]{Stacks}, as are the ranks of the maps from
$V^{\otimes n}$ and the degree of $L$. This step concerns only
$\delta_n$ and the right side of \eqref{eq:effective}. We use no
invariance of minima over projections under an extension of constants.
We may thus work over an infinite field.

\smallskip\noindent\textit{Frames and a pencil.}
Call $T\in V^{r-1}$ a frame if its entries are independent in every
geometric fibre of $\EE$. The frames form a dense open $G$.
Indeed, at a fixed geometric point the bad tuples have codimension
two by the rank condition on $r$ by $r-1$ matrices, since evaluation
is onto. The incidence over the curve therefore has dimension at most
$\dim V^{r-1}-1$, and its projection is closed by properness.
For $T=(t_1,\ldots,t_{r-1})$ the frame vectors give the first map in
\[
 0\longrightarrow\OO_Y^{r-1}\overset{T}{\longrightarrow}\EE
 \overset{q_T}{\longrightarrow}L\longrightarrow0,\qquad
 q_T(v)=v\wedge t_1\wedge\cdots\wedge t_{r-1}.
\]
Completing the frame locally to a basis proves exactness.
Let $W_T$ be the image of $V\to H^0(Y,\EE)\xrightarrow{H^0(q_T)}H^0(Y,L)$.
It generates $L$. Since $k$ is infinite, choose $T_0\in G(k)$ and
then two sections in $W_{T_0}$ with no common zero. The same
incidence count gives a nonempty open set of such pairs over $k$.
Their pencil defines $p:Y\to\mathbf P^1$
with $p^*\OO(1)=L$. It is finite and surjective since $d>0$ and $Y$ is an integral
projective curve. The pushforward of $\OO_Y$ is torsion-free on
the regular base, hence locally free of rank $d$ by the degree
formula \cite[Tag 0AYZ]{Stacks}. Thus $p$ is flat and each geometric
fibre has length $d$.

\smallskip\noindent\textit{Strict growth on one fibre.}
Let $Z=\operatorname{Spec} A$ be a geometric fibre over an algebraically
closed field $\Omega$. Trivialize $L$ on $Z$, and denote the restrictions
of the spaces $W_T$ by $W_T|_Z\subset A$, taking spans over $\Omega$.
Each space contains a unit. Vanishing at any support point cuts
out a proper linear subspace, and finitely many such subspaces
cannot cover the space over the infinite field $\Omega$.
Thus multiplication by $W_T|_Z$ never decreases the dimension
of a subspace $U\subset A$. Assume that $U$ contains a unit.
We claim that if $U\ne A$, it increases dimension for a dense open
set of frames.

Choose $e_1,\ldots,e_r\in V_\Omega$ giving a basis on $Z$ such
that each tuple $T^{(j)}$ omitting $e_j$ is a frame on $Y_\Omega$.
Independence at each support point suffices by Nakayama's lemma.
These and the omission conditions are finitely many nonempty open
conditions on $V_\Omega^r$. Put $a=(e_1\wedge\cdots\wedge e_r)|_Z\in A^\times$
and $W_j=W_{T^{(j)}}|_Z$. For $v\in V_\Omega$ write
$v|_Z=\sum_j c_j(v)e_j|_Z$. Then
\[
 q_{T^{(j)}}(v)|_Z=(-1)^{j-1}c_j(v)a .
\]
Taking $v=e_j$ gives $a\in W_j$. If no omission gives growth,
$UW_j=aU$ for every $j$, so every $c_j(v)$ preserves $U$.
Extend the $e_j$ to a basis of $V_\Omega$. The coefficients
for the added vectors are the affine coordinates of the normalized
quotient matrix on the corresponding Grassmannian chart.
The closed immersion of $Z$ into the Grassmannian factors through
this chart and remains a closed immersion there. Its coordinate
ring therefore surjects onto $A$, including all nilpotents.
Thus $U$ is an ideal containing a unit, a contradiction.
Strict growth is open by the minors of the product map.

\smallskip\noindent\textit{Simultaneous generation.}
We claim that for a general $d$-tuple of frames the products
$W_{T_1}\cdots W_{T_d}$ generate $p_*L^d$ on the entire base.
On a fixed geometric fibre put $U_0=\Omega\cdot1$ and
$U_j=U_{j-1}(W_{T_j}|_Z)$. Each $U_j$ contains a unit by
induction, and the dimensions never decrease.
If the final dimension is less than $d$,
at most $d-2$ of the $d$ steps increased the dimension. Thus at
least two steps gave no growth before reaching $A$. For $d=1$
failure is impossible.

Stratify $G_\Omega^d$ by the finitely many sequences of dimensions
$\dim U_j$. The strata are locally closed by minors. For a sequence
ending below $d$, map each prefix stratum to the preceding one by
forgetting the last frame.
At an increase the fibre dimension is at most $\dim G$. At a
step with no growth it is at most $\dim G-1$ by the preceding
claim, applied to each fixed prefix. Adding these bounds shows
that the failure locus has codimension at least two on this fibre.

Over $\mathbf P^1\times G^d$ the universal product map from the
trivial bundle with fibre $V^{\otimes d}$ to the pullback of
$p_*L^d$ has a closed rank-drop locus. Since $p$ is affine, its
pushforward commutes with arbitrary base change and has no higher
direct images on quasi-coherent sheaves \cite[Tag 02KG]{Stacks}.
The fibres of the locus over $\mathbf P^1$ are precisely the failure
loci above, so its dimension is at most $d\dim G-1$. Projection
to $G^d$ is proper, hence its image misses a nonempty open set.
Choose a $k$-point there. Surjectivity on fibres gives generation
by Nakayama's lemma.

\smallskip\noindent\textit{From generation to all sections.}
Write $\mathcal F=p_*L^d$, of rank $d$. We can choose $d+1$ linear
combinations of the products generating $\mathcal F$, again by the
codimension-two rank condition over a curve. Their kernel is a line
bundle $\OO_{\mathbf P^1}(-D)$, where
\[
 D=\deg\mathcal F=\chi(Y,L^d)-d=d^2+\chi(Y,\OO_Y)-d\le d^2 .
\]
The equalities use the degree formula \cite[Tag 0AYQ]{Stacks}.
For the inequality, let $D_0$ be the fibre over a $k$-point of
$\mathbf P^1$. Since $D_0$ is nonempty, the field
$k_Y=H^0(Y,\OO_Y)$ \cite[Tag 0BUG]{Stacks} injects into
$H^0(D_0,\OO_{D_0})$. Thus $\chi(Y,\OO_Y)\le[k_Y:k]\le d$.
For $t\ge d^2-1$, twisting the generating sequence by $\OO_{\mathbf P^1}(t)$ gives
\[
 0\longrightarrow\OO(t-D)\longrightarrow\OO(t)^{d+1}
 \longrightarrow\mathcal F(t)\longrightarrow0.
\]
Since $t-D\ge-1$, the kernel has vanishing $H^1$ \cite[Tag 01XS]{Stacks}.
By the projection formula, the products times degree-$t$ forms in the
pencil therefore span $H^0(Y,L^{d+t})$. Taking $t$ more copies of the frame $T_0$ proves
that for each $s\ge N$ some $s$-tuple has product $H^0(Y,L^s)$.

\smallskip\noindent\textit{Lifting through the tensor filtration.}
For fixed $n$ choose frames $T_1,\ldots,T_n$ such that
$\prod_{j\in I} W_{T_j}=H^0(Y,L^{|I|})$ for every $I\subseteq[n]$
of size at least $N$. Each requirement is a nonempty open condition
by the previous step and the minors of the multiplication map.
There are finitely many, and $G^n$ is open in affine space over
an infinite field.

In slot $j$ let $A_j=\ker q_{T_j}\simeq\OO_Y^{r-1}$. Filter $\EE_n$
by $F_s$, the sum of tensor products allowing $\EE$ in at most
$s$ slots and requiring $A_j$ in all others. Then $F_{-1}=0$,
$F_n=\EE_n$, and
\[
 F_s/F_{s-1}\simeq
 \bigoplus_{\substack{I\subseteq[n]\\ |I|=s}}
 L^s\otimes\bigotimes_{j\notin I} A_j .
\]
Changing a lift in any slot of $I$ gives a term in $F_{s-1}$.
Local splittings verify the isomorphism and the subbundle property.
Let $H_j\subset H^0(Y,A_j)$ be the $k$-span of the $r-1$ frame
vectors of $T_j$. They form an $\OO_Y$-basis of $A_j$, so
$A_j\simeq\OO_Y\otimes_k H_j$. For $|I|=s$ we obtain
\[
 H^0\Big(Y,L^s\otimes\bigotimes_{j\notin I} A_j\Big)
 \simeq H^0(Y,L^s)\otimes_k\bigotimes_{j\notin I} H_j .
\]
Both sides are $(r-1)^{n-s}$ copies of $H^0(Y,L^s)$ indexed by
choices of frame vectors. Since $H^0(Y,A_j)=k_Y\otimes_k H_j$,
replacing $H_j$ by $H^0(Y,A_j)$ while tensoring over $k$ can
overcount when $k_Y\ne k$. With full section spaces the tensor
products on the right would have to be taken over $k_Y$.

For $s\ge N$, take vectors of $V$ in the slots of $I$ and frame vectors
elsewhere. Their products lie in $R_n\cap H^0(Y,F_s)$ and map only
to the $I$-summand. For each choice of the frame vectors the products
in $I$ span the corresponding copy of $H^0(Y,L^s)$. Thus any section can be reduced, by subtracting such lifts
from the top down, to one in $H^0(Y,F_{\min(n,N-1)})$.
Bounding this dimension by the sum for the remaining graded pieces
gives the first inequality in \eqref{eq:effective}.

Finally $D_0\in |L|$ is an effective Cartier divisor. Each $L^j|_{D_0}$
is trivial since $D_0$ is Artinian. Adding $D_0$ successively gives
$h^0(Y,L^s)\le [k_Y:k]+sd\le d(s+1)$.
Use $\binom ns\le n^s/s!$, $r-1\ge1$ and
$\sum_{s\ge0}(s+1)/s!=2e$ for the second inequality.
\end{proof}

This argument estimates the full missing dimension directly.
An alternative route in \cite[Corollary A.1]{Main} controls the Euler
term $\chi(Y,\EE_n)-\dim_k R_n$ by an eventual expansion in integer
exponential bases. To obtain $\delta_n$ that way one must also estimate
$h^1(Y,\EE_n)$. Neither the expansion nor its starting index enters
Proposition~\ref{prop:missing}. For $r=1$ the empty frame gives $q_T=\mathrm{id}_L$.
The argument through generation of all sections still applies,
so $\delta_n=0$ for $n\ge N$ and $w_1(n)=n\Delta+\chi_k(\OO_Y)$
for large $n$. The first bound in \eqref{eq:effective} also holds
for $n<N$ with $0^0=1$. The second uses $r\ge2$.

\section{The profile and the lower tail}\label{sec:tails}
Let $\Lambda$ take the value $\lambda_u$ on each equiprobable
letter $u\in[r]$ and put $T_n=\sum_{j=1}^n\Lambda_j$ for independent copies $\Lambda_j$ of $\Lambda$. Its atoms with multiplicity are exactly the $s_{l,n}$.
Write $y_+=\max(y,0)$. For an integrable real variable $U$ define
\[
 \Psi_\alpha(U)=\sup_{t\in\mathbb R}
 \{\alpha t-\Exp(t-U)_+\},\qquad 0\le\alpha\le1 .
\]
At an interior fraction the supremum occurs at any $\alpha$-quantile,
by the one-sided derivatives. Thus $\Psi_\alpha$ integrates the values below the quantile
and includes the required fraction of any atom there. At the endpoints use limits as $t\to\pm\infty$. In particular
$\Psi_{i/M}(T_n)=S_i(n)/M$.

\begin{proof}[Proof of Corollary~\ref{cor:clt}]
If $\sigma=0$ then $S_i(n)/M=\alpha n\mu$ exactly. Otherwise put
$U_n=(T_n-n\mu)/(\sigma\sqrt n)$ and let $G$ be standard normal.
Apply Chen's Wasserstein bound \cite[eq.~(10)]{ChenStein}
to the independent summands $(\Lambda_j-\mu)/(\sigma\sqrt n)$
of $U_n$, whose variances sum to one. The functions
$y\mapsto(t-y)_+$ are $1$-Lipschitz, so
\[
 \sup_t\left|\Exp(t-U_n)_+-\Exp(t-G)_+\right|
 \le \frac{3\Exp|\Lambda-\mu|^3}{\sigma^3\sqrt n}.
\]
Taking suprema gives the same bound for the difference of
$\Psi_\alpha$ uniformly in $\alpha$. Integration gives
$\Psi_\alpha(G)=\int_{-\infty}^{\Phi^{-1}(\alpha)} y\phi(y)\,dy
=-L(\alpha)$. Rescale using $\Psi_\alpha(c+dU)=\alpha c+d\Psi_\alpha(U)$
for $d>0$. Dividing Theorem~\ref{thm:slope} by $M$ and applying
Proposition~\ref{prop:missing} contributes
$O(\alpha+n^A((r-1)/r)^n)=O(1)$. This proves \eqref{eq:profile}, and division by
$\alpha\ge\epsilon$ gives \eqref{eq:gauss}. The order $O(1)$ in
\eqref{eq:profile} cannot be replaced by $o(1)$ uniformly. For the
complete presentation of Section~\ref{sec:two} at $i=M$ the error
is exactly one.
\end{proof}

\begin{theorem}[Vanishing fractions]\label{thm:tails}
Let $i=i_n$ and $\ell_n=\log(M/i)$. The first two assertions use
the bound \eqref{eq:missing} on $\delta_n$. If $\sigma>0$,
$\ell_n\to\infty$ and $\ell_n=o(n)$, then
\begin{equation}\label{eq:mod}
 n\mu-\frac{w_i(n)}i\sim \sigma\sqrt{2n\ell_n}.
\end{equation}
If $\ell_n/n\to\theta$ with $0\le\theta<\log(r/(r-1))$, then,
including the case $\sigma=0$,
\begin{equation}\label{eq:ld}
 \lim_{n\to\infty}\frac{w_i(n)}{ni}
 =\min\left\{\sum_u p_u\lambda_u:\ p_u\ge0,\ \sum_u p_u=1,\
                 \sum_u p_u\log(rp_u)\le\theta\right\}
\end{equation}
with $0\log 0=0$. Without invoking \eqref{eq:missing}, \eqref{eq:ld} holds whenever
$\ell_n/n\to\theta\in[0,\log r]$ and $\delta_n=o(ni)$.
\end{theorem}
\begin{proof}
If $\lim\ell_n/n<\log(r/(r-1))$, eventually $i\ge\beta^n$
for some $\beta>r-1$. Thus \eqref{eq:refined} and \eqref{eq:missing}
allow us to replace $w_i(n)/i$ by $S_i(n)/i$ at a cost $O(1)$.
For \eqref{eq:ld} alone a cost $o(n)$ suffices, which follows
already from \eqref{eq:refined} when $\delta_n=o(ni)$.

For \eqref{eq:mod}, let $U=\mu-\Lambda$ and
$\psi(t)=\log\Exp e^{tU}=\sigma^2t^2/2+O(t^3)$ near zero.
Write $W_n=n\mu-T_n$ and let $A_i$ be its top $i$ average.
Jensen's inequality gives $tA_i\le\ell_n+n\psi(t)$ for $t>0$.
With $t=\sqrt{2\ell_n/n}/\sigma$ this yields
$A_i\le(1+o(1))z_n$, where $z_n=\sigma\sqrt{2n\ell_n}$.

Fix $0<c<1$ and now use $t=c\sqrt{2\ell_n/n}/\sigma$.
Under the tilted probability of density $\exp(tW_n-n\psi(t))$
the mean is $n\psi'(t)=c z_n+o(z_n)$ and the variance
$n\psi''(t)=O(n)$. Thus $|W_n-c z_n|\le\eta z_n$ has tilted
probability tending to one for every fixed $\eta>0$. Returning
to the original probability gives this event mass at least
\[
 (1-o(1))\exp\big(-(c^2+2c\eta+o(1))\ell_n\big).
\]
For $c^2+2c\eta<1$ this exceeds $i/M$, so $A_i\ge(c-\eta)z_n$.
Let $\eta\downarrow0$, then $c\uparrow1$.

Write $\kappa(\theta)$ for the minimum in \eqref{eq:ld} and
$I(p)=\sum p_u\log(rp_u)$. By Stirling's bounds each of the at most
$(n+1)^r$ types $p$ has multinomial probability
$\exp(-nI(p)+O_r(\log(n+1)))$. For every $\varepsilon>0$, the compact set with
mean at most $\kappa(\theta)-\varepsilon$ is empty or has minimum
$I$ strictly greater than $\theta$. Its mass is $o(i/M)$.
Since the values of $T_n/n$ are bounded, the bottom average has
limit inferior at least $\kappa(\theta)$. If $\theta>0$, mix a minimizer
slightly with the uniform distribution to obtain a mean within
$\varepsilon$ and $I<\theta$. Approximating by types gives a
single type of mass greater than $i/M$ for all large $n$, proving
the matching upper bound. At $\theta=0$ use the full mean $\mu$.
\end{proof}

\subsection*{How the two tail formulas meet}
Put $g(\beta)=\log\Exp e^{-\beta\Lambda}$ and
$p_{\beta,u}=r^{-1}e^{-\beta\lambda_u-g(\beta)}$. For $\theta\ge0$,
\[
 \kappa(\theta)=\sup_{\beta>0}\frac{-\theta-g(\beta)}{\beta}.
\]
Relative entropy gives $I(p)+\beta\sum_u p_u\lambda_u+g(\beta)\ge0$,
hence the lower bound on $\kappa$. For $\sigma>0$,
$I(p_\beta)=\beta g'(\beta)-g(\beta)$ has derivative
$\beta\,\operatorname{Var}_{p_\beta}(\Lambda)>0$ and rises from zero to
$\log(r/m_0)$, where $m_0$ counts the minimum letters. In the interior,
$p=p_\beta$ with $I(p_\beta)=\theta$ gives equality. At zero let
$\beta\downarrow0$. At and above $\log(r/m_0)$ let $\beta\to\infty$
and use the uniform law on the minimum letters. For $\sigma=0$
both sides equal $\mu$.

If $\sigma>0$, then $g(\beta)=-\mu\beta+\sigma^2\beta^2/2+O(\beta^3)$
near zero, so $I(p_\beta)=\sigma^2\beta^2/2+O(\beta^3)$. Hence
$\kappa(\theta)=-g'(\beta)=\mu-\sigma\sqrt{2\theta}+O(\theta)$
as $\theta\downarrow0$. This explains the coefficient in \eqref{eq:mod}.
The tilt argument controls the moving fractions.

At $\theta=\log(r/(r-1))$, \eqref{eq:missing} gives $\delta_n=o(ni)$
if $i/(n^{A-1}(r-1)^n)\to\infty$. The next examples show that
\eqref{eq:ld} can hold or fail at this same $\theta$.

\endgroup
\clearpage
\begingroup
\setlength{\parskip}{.7pt plus .4pt}
\setlength{\abovedisplayskip}{7pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 1pt minus 2pt}
\section{Why the generating sections still matter}\label{sec:counter}

\subsection{Two presentations of the same balanced bundle}\label{sec:two}
Fix $a\ge2$ and let $F=k(t)$. On $\mathbf P^1$ take
$B=\OO(a)^{\oplus r}$. Use columns supported in one direction at a
time. In each of the first $r-1$ directions use just $1,t^a$,
and in the last use $1,t,\ldots,t^a$. These stand for homogeneous
forms of degree $a$. They generate the bundle everywhere.
The quotient point map is a closed embedding. Indeed it factors
through the product of the line quotient spaces of the individual
blocks. The last block is the complete Veronese embedding, and
the Pl\"ucker map on the product is the Segre embedding into a
linear subspace. Hence $Y\simeq\mathbf P^1$ with degree $ra$, and all
normalized slopes equal $a$.

Every output word has its own independent scalar space. A word
avoiding the last direction gives $1,t^a,\ldots,t^{an}$, of
dimension $n+1$. A word using that direction $j\ge1$ times gives
all exponents $0,\ldots,an$, since the intervals
$al+[0,aj]$ for $0\le l\le n-j$ have no gaps. For any rank-$i$ quotient, some $i$ coordinate
vectors have independent images, so their scalar dimensions add.
Keeping the $i$ coordinates of smallest dimension attains the
resulting lower bound. We will use this observation throughout.
Thus with $N_n=(r-1)^n$,
\begin{equation}\label{eq:counter}
 w_i(n)=i(an+1)-(a-1)n\min(i,N_n),\qquad S_i(n)=ian.
\end{equation}
Using complete generators in every direction instead gives
$w_i(n)=i(an+1)$ for every $i$. Zero columns may be appended to
the first system to match the input dimensions. This embeds its
Grassmannian as the closed locus killing the new directions, a
linear inclusion in Pl\"ucker coordinates. At $i=N_n$
the two limits of $w_i(n)/(ni)$ are $1$ and $a$. The same failure
occurs at every smaller rank. Here
$\delta_n=(a-1)n(r-1)^n$ in the first presentation and zero
in the complete one. Equation~\eqref{eq:ld} would predict $a$ in
both cases at $\theta=\log(r/(r-1))$ if imposed unconditionally.
Thus the base $r-1$ cannot be lowered uniformly over presentations.
There is no such restriction for complete generators in this example.

\subsection{Exact losses in a sparse family}\label{sec:sparse}
Fix $b\ge0$, an integer, and put $a=2b+2$. Keep the same first
$r-1$ directions. For the last take the exponent set $\{0,1,a-1,a\}$.
It has three elements at $b=0$ and four otherwise. In homogeneous
coordinates $[u:v]$ on the line the first and last forms are $u^a,v^a$.
Their target charts pull back to $u\ne0$ and $v\ne0$. The respective
ratios recover $v/u$ and $u/v$, so the restrictions are graphs,
hence closed immersions. These charts cover the image, which is
closed by properness. Thus $Y\simeq\mathbf P^1$, all slopes are $a$
and $S_i(n)=ian$.

For a word with $j$ last-direction letters write $\mathcal A_{n,j}$
for its set of exponents. Define the missing dimension on this
coordinate and the number of such coordinates by
\[
 d_{n,j}=an+1-|\mathcal A_{n,j}|,\qquad
 N_{n,j}=\binom nj(r-1)^{n-j}.
\]
The full section space has $an+1$ dimensions per coordinate.

\begin{proposition}[Exact coordinate losses]\label{prop:exact}
For $n\ge\max(1,2b)$ and $0\le j\le n$,
\begin{equation}\label{eq:coord}
 d_{n,j}=
 \begin{cases}
 (2b+1-2j)n+j(j-1),&0\le j\le b,\\
 (2b-j)_+\,(2b+1-j)_+,&b<j\le n.
 \end{cases}
\end{equation}
In particular $d_{n,j}=0$ for $j>b$ and $j\ge2b$.
For fixed $r,b$ and the same range of $n$, the total missing dimension satisfies
\begin{equation}\label{eq:total}
 \delta_n=\sum_{j=0}^n N_{n,j}d_{n,j}
 \asymp_{r,b} n^{\max\{b+1,\,2b-1\}}(r-1)^n .
\end{equation}
\end{proposition}
\begin{proof}
The last exponent set is the sum of $\{0,a-1\}$ and $\{0,1\}$.
Consequently every exponent has the form
\[
 ak+(a-1)l+v,\qquad 0\le k\le n-j,\quad 0\le l,v\le j
\]
with independent integer choices. At fixed $h=k+l$ we have
$\max(0,h-n+j)\le l\le\min(j,h)$. All possible $v-l$
form a consecutive integer interval. Thus $\mathcal A_{n,j}$ is
the union, for $0\le h\le n$, of the integer intervals
\[
 [\,ah-\min(j,h),\ ah+j-(h-n+j)_+\,].
\]
Both endpoints increase with $h$, and the extremes are $0$ and
$an$. Count the missing integers in the gap after interval $h$.
For $0\le h<n$ the count is
\begin{equation}\label{eq:gaps}
 g_h=\big(2b+1-2j+(j-1-h)_++(j-n+h)_+\big)_+ .
\end{equation}
The gap count holds even for $n<2b$.
If $j\le b$, the constant inside the outer positive part is
positive. Each inner positive part sums to $\binom j2$, giving
the first line of \eqref{eq:coord}.

If $j>b$, the constant is negative. With at most one inner
term positive, \eqref{eq:gaps} becomes
\[
 g_h=(2b-j-h)_++(2b-j-(n-1-h))_+ .
\]
This identity still holds when both inner terms are positive.
In that case the expression inside the outer positive part in
\eqref{eq:gaps} is $2b-n\le0$, and $n-j<h<j-1$ forces both
terms in the last display to vanish. Summing the two triangular
sequences gives $(2b-j)_+(2b+1-j)_+$.

The equality in \eqref{eq:total} follows by direct sum.
For fixed $j$, $N_{n,j}\asymp_{r,j}n^j(r-1)^n$. The indices
$j\le b$ contribute order $n^{b+1}(r-1)^n$, with the largest
order at $j=b$. When $b\ge2$ the remaining nonzero terms end at
$j=2b-1$, with $d_{n,2b-1}=2$, giving order $n^{2b-1}(r-1)^n$.
For $b=0,1$ the second range contributes zero. This proves
\eqref{eq:total}. The exponent is $\max\{a/2,a-3\}$. At $b=0$
one has $\delta_n=n(r-1)^n$ exactly. The comparison in
\eqref{eq:total} extends to all $n\ge1$ by adjusting constants,
since $d_{n,0}=(2b+1)n>0$ for every $n\ge1$.
\end{proof}

At $b=3$ and $n=200$, the losses illustrate the transition.
\[
\begin{array}{c|rrrrrrr}
 j & 0&1&2&3&4&5&6\\ \hline
 d_{200,j} &1400&1000&602&206&6&2&0
\end{array}
\]
The losses at $j=4,5$ stay bounded as $n$ grows. Their multiplicities explain why
the total loss can be a poor estimate at a prescribed rank.

\subsection{The sharp rank threshold for this family}\label{sec:threshold}
Let $H_{n,j}=\sum_{l=0}^j N_{n,l}$ with $H_{n,-1}=0$, and put
\[
 J_n=H_{n,b}\asymp_{r,b}n^b(r-1)^n,\qquad
 \mathcal D_i(n)=i(an+1)-w_i(n).
\]
Thus $J_n$ counts the words in the first range of \eqref{eq:coord}.
We assume $n\ge\max(1,2b)$ below.

Replacing a letter with exponents $\{0,a\}$ by one from the last
direction can only enlarge the exponent set. Thus the losses
decrease weakly with $j$, and the cheapest $i$ coordinates carry
the largest $i$ losses. If $H_{n,j-1}<i\le H_{n,j}$, the exact loss is
\begin{equation}\label{eq:prefix}
 \mathcal D_i(n)=\sum_{l<j}N_{n,l}d_{n,l}
                    +(i-H_{n,j-1})d_{n,j}.
\end{equation}
For $j\le b$ the loss lies between $n$ and $(2b+1)n$. For
$j>b$ it is at most $b(b-1)$ by \eqref{eq:coord}. Hence
\begin{equation}\label{eq:sandwich}
 n\min(i,J_n)\le\mathcal D_i(n)
 \le (2b+1)n\min(i,J_n)+b(b-1)(i-J_n)_+ .
\end{equation}
\begin{theorem}[Projection thresholds]\label{thm:threshold}
For every sequence $1\le i=i_n\le r^n$,
\begin{align}
 w_i(n)=S_i(n)+O(i)
 &\quad\Longleftrightarrow\quad
 i=\Omega\big(n^{b+1}(r-1)^n\big),\label{eq:bounded}\\
 w_i(n)/(ni)\longrightarrow a
 &\quad\Longleftrightarrow\quad
 i/\big(n^b(r-1)^n\big)\longrightarrow\infty .\label{eq:relative}
\end{align}
Here $\Omega$ means an eventual lower bound by a positive constant
multiple, with constant allowed to depend on the sequence.
\end{theorem}
\begin{proof}
Since $w_i(n)-S_i(n)=i-\mathcal D_i(n)$, bounded error per output
is equivalent to bounded $\mathcal D_i(n)/i$. By
\eqref{eq:sandwich} this is equivalent to
$n\min(1,J_n/i)=O(1)$. As $n$ tends to infinity, this holds exactly
when $i$ is eventually at least a positive multiple of $nJ_n$.
Likewise $w_i(n)/(ni)=a+1/n-\mathcal D_i(n)/(ni)$ tends to $a$
exactly when $\min(1,J_n/i)\to0$. These are the two assertions.
\end{proof}

A direct lower bound even at $n=2b-1$ is
$\delta_n\ge\binom{n}{2b-1}(r-1)^{n-2b+1}$ for $b\ge1$ and
$n\ge2b-1$. Each word with $2b-1$ last-direction letters misses
the exponent $a-2=2b$, which requires $2b$ ones since all larger
positive letters already exceed the target.

For $b\ge3$, using only $\delta_n$ in \eqref{eq:refined} gives
a sufficient rank scale too large by a factor of order $n^{b-2}$.
Equation~\eqref{eq:prefix} counts only losses in the chosen coordinates.
There is still no single polynomial multiplier of $(r-1)^n$
that guarantees bounded error per output for every presentation
of rank $r$. Given a proposed degree, take $b$ larger and set
$i=J_n$. Then \eqref{eq:sandwich} gives $S_i(n)/i-w_i(n)/i\ge n-1$.

\subsection{A smooth genus-one test}\label{sec:elliptic}
Over $\mathbb F_2$ let $Y$ be the plane cubic
$Y_1^2 Z+Y_1Z^2=X_1^3$. Its three partial derivatives are the
squares of the coordinates in some order, so it is smooth of
genus one. Put $F=\mathbb F_2(Y)$ and $\mathcal L=\OO_Y(1)$. Present $\mathcal L^{\oplus2}$
using $Y_1,Z$ in the first direction and $X_1,Y_1,Z$ in the
second. The pencil has no base point on $Y$, and the second
system embeds it. The product and Segre argument from
Section~\ref{sec:two} identifies this curve with the Pl\"ucker
closure. Both normalized slopes are $3$.

The homogeneous ring is free over $\mathbb F_2[Y_1,Z]$ on
$1,X_1,X_1^2$ by the monic cubic relation. In degree $n\ge1$
its dimension is $3n$, equal to $h^0(Y,\mathcal L^n)$ by
Riemann--Roch. A word with $j$ second-direction letters can use
exactly the basis powers $X_1^l$ for $0\le l\le\min(j,2,n)$,
each with all binary forms of degree $n-l$. Indeed reduction by
the cubic only lowers $X_1$-degree, and these powers can be placed
in distinct second-direction slots. The respective dimensions
for $j=0,1,\ge2$ are $n+1,2n+1,3n$. At $n=1$ only the first
two occur, giving $(w_1,w_2,\delta_1)=(2,5,1)$. In general
\begin{equation}\label{eq:genus}
 \begin{aligned}
 w_i(n)&=3ni-(2n-1)-(n-1)\min(n,i-1),\\
 \delta_n&=(2n-1)+n(n-1)=n^2+n-1 .
 \end{aligned}
\end{equation}

\subsection{An exact minimum on the regular nonsmooth cubic}\label{sec:seven}
Return to the curve $X$ of Section~\ref{sec:nonsmooth}. Thus
$k=\mathbb F_3(s)$, $y^2=z^3-s$, and we take $F=K=k(X)$.
Write $P=P_\infty$. Consider the seven-column matrix
\[
 \pi=\begin{pmatrix}
 1 & z & y & 0 & 0 & z^2 & zy\\
 0 & 0 & 0 & 1 & z & y & z^2
 \end{pmatrix}.
\]
\begin{proposition}[A nonsplit presentation]\label{prop:seven}
The quotient has Pl\"ucker curve $X$ and bundle $E=V(3P)$ for
the nonsplit extension in Section~\ref{sec:nonsmooth}. It satisfies
\[
 R_n=H^0(X,E^{\otimes n}),\qquad
 \dim_k R_n=7n\,2^{n-1}\qquad(n\ge1).
\]
For every $n\ge2$ the exact rank-three minimum is
\begin{equation}\label{eq:seven}
 w_3(n)=9n+3 .
\end{equation}
\end{proposition}

\begin{proof}
\textit{The bundle and its sections.}
Near $P$ the coordinates $u=z/y$ and $w=1/y$ satisfy
$w(1+sw^2)=u^3$. Thus $u$ is a uniformizer, $v_P(y)=-3$ and
$v_P(z)=-2$. The dualizing line is trivial by adjunction for the
plane cubic. Hence $h^0(X,\OO_X(P))=1$ by Riemann--Roch and
$\dim_k\operatorname{Ext}^1(\OO_X(P),\OO_X)=1$ by duality
\cite[Tag 0BS6]{Stacks}.

Trivialize $V$ off $P$ and give its lattice at $P$ the basis
$(1,0),(u^{-2},u^{-1})$. Projection onto the second coordinate gives
an extension of $\OO_X(P)$ by $\OO_X$. A splitting would send $1$
to $(a,1)$ off $P$, with $a$ regular there. At $P$ it would send
the local generator $u^{-1}$ to
\[
 (au^{-1},u^{-1})=(u^{-2},u^{-1})+u^{-1}(a-u^{-1})(1,0).
\]
Thus $a-u^{-1}\in u\OO_{X,P}$, so $a$ has a simple pole at $P$.
This contradicts $H^0(X,\OO_X(P))=k$. All nonzero extension classes
differ by a scalar, so the middle term is isomorphic to the $V$
of Section~\ref{sec:nonsmooth}.

For $(a,b)$ regular off $P$, membership in $H^0(X,E)$ requires
just two further tests at $P$, namely $v_P(b)\ge-4$ and
$v_P(a-u^{-1}b)\ge-3$. In the sixth column $a-u^{-1}b=z^2-y^2/z=s/z$
has valuation two at $P$ despite its pole over $z=0$. In the seventh
column it vanishes. The first three
columns form a basis for the subline sections $H^0(3P)$, where
$H^0(lP)$ abbreviates $H^0(X,\OO_X(lP))$. The last four lift a
basis of $H^0(4P)$. Both line systems generate, so the seven
columns generate $E$.

The minors between the two blocks contain all products of the
two line systems. They give the Segre embedding of the graph of
the $|4P|$ map over the plane embedding $|3P|$
\cite[Tag 01WD]{Stacks}. Adding the other minors preserves the
closed immersion. Indeed on each chart defined by a nonzero block
minor it merely adds coordinates to a closed immersion, and the
image is closed by properness. Thus $Y\simeq X$ and $\Delta=7$.

The affine ring has basis $z^j,z^j y$ for $j\ge0$, with distinct
pole orders. The pole orders of nonzero elements of $H^0(lP)$
are therefore $0,2,3,\ldots,l$ for $l\ge2$. For $l,m\ge3$ the
sum of these order sets is the order set for $(l+m)P$. A product
of each order gives a basis, proving surjectivity of multiplication.
Filter $E^{\otimes n}$ by the number of slots outside the subline
$\OO_X(3P)$. In a graded summand with $j$ quotient slots, products
of the chosen lifts in those slots and subline sections elsewhere
span $H^0((3n+j)P)$ and have no components in other summands of
that level. Successive subtraction proves the assertion about $R_n$.
Summing $\binom nj(3n+j)$ gives the dimension.

\smallskip\noindent\textit{A rank-three quotient.}
Let $f:\mathbf P^1_{k'}\to X$ be the cover of Section~\ref{sec:nonsmooth},
so $c^3=s$, $k'=k(c)$, $z=c+t^2$ and $y=t^3$. Its function field is
$K(t)=k'(t)$ since $c=z-t^2$. The extension has degree three, also
seen from the valuation one of $y$ at the closed point above $y=0$.
Since $z,y$ are polynomials in $t$, the affine line maps into
$X\setminus\{P\}$. Only infinity lies over $P$, and there
$f^*u=t^{-1}(1+ct^{-2})$ vanishes simply.
The change $(a,b)\mapsto(a-tb,b)$ splits $f^*V$ into
$\OO\oplus\OO(1)$. Indeed
\[
 (u^{-1}-t)u^{-1}=-ct^4/(t^2+c)^2
\]
is regular there with residue $-c$. Thus the local basis above
becomes $(1,0),((u^{-1}-t)u^{-1},u^{-1})$, as required.
In particular $f^*E=\OO(3)\oplus\OO(4)$.

Put $B_n=E^{\otimes n}$ for this example. Adjunction for the
projection $p_n:f^*B_n\to\OO(3n)$ onto the unique bottom summand gives
\[
 \alpha_n:B_n\longrightarrow f_*\OO_{\mathbf P^1_{k'}}(3n),\qquad
 P_n\Big(\bigotimes_j(a_j,b_j)\Big)=\prod_j(a_j-tb_j)
\]
where $P_n$ is the generic fibre of $\alpha_n$ over $K$.
For $n\ge2$ the image contains $1,t,t^2$ up to signs, so the rank over $K$ is three.

The bundle map is onto. On the affine chart put $A=k[z,y]/(y^2-z^3+s)$.
The cover ring $k'[t]$ equals $A[t]$ inside $K(t)$, since $c=z-t^2$.
As $t^3=y$, the images $1,t,t^2$ generate it as an $A$-module.
Over $P$ the fibre is $\operatorname{Spec}k'$ since
$(f^*u)=(t^{-1})$ at infinity. Using $u^{-3}$ as the twisting frame, the
two local generators of $E$ give bottom coefficients $1,-c$ on
this fibre. Products for $n\ge2$ span $1,c,c^2$ over $k$.
Nakayama's lemma gives the claim. Write $Q_0=f_*\OO(3n)$,
a vector bundle since it is torsion-free on the regular curve.
Since $X$ has genus one and $[k':k]=3$, we have
\[
 \deg_k Q_0=\chi_k(X,Q_0)=h^0(X,Q_0)=3(3n+1).
\]
Thus $P_n$ gives the required upper bound. This step needs only
containment of the image of sections in $H^0(X,Q_0)$.

\smallskip\noindent\textit{The lower bound for every quotient.}
Given any rank-three quotient at the generic point, take its
saturated kernel $\mathcal K\subset B_n$ and put $Q=B_n/\mathcal K$. These are
bundles on the regular curve $X$. Since $R_n$ is the full section
space and $\dim_k R_n=\deg_k B_n$, the dimension retained is
\[
                         \deg_k B_n-h^0(X,\mathcal K).
\]
Every bundle quotient of $B_n$ of rank $a$ has degree at least
$3na$. Pull back to the cover, which preserves the degree here
since $\gamma=1$, and take the determinant of $a$ generically
independent summands, each of degree at least $3n$.

First suppose $h^1(X,\mathcal K)>0$. Start with $\mathcal K_0=\mathcal K$.
While $h^1(X,\mathcal K_j)>0$, duality and $\omega_X\simeq\OO_X$ give a
nonzero map $\mathcal K_j\to\OO_X$. Its image is an invertible ideal
on the regular curve, with at most one independent section. Passing to
its kernel $\mathcal K_{j+1}$ drops the rank by one and loses at most
one section. The quotient $B_n/\mathcal K_{j+1}$ is locally free as
an extension of $B_n/\mathcal K_j$ by that ideal. The process stops after $l\ge1$ steps with
$h^0(X,\mathcal K_l)=\deg_k \mathcal K_l$ by Riemann--Roch. The retained dimension
is at least
\[
              \deg_k(B_n/\mathcal K_l)-l\ge 3n(3+l)-l>9n+3
              \qquad(n\ge2).
\]

It remains to treat $h^1(X,\mathcal K)=0$. Now the retained dimension is
$\deg_k Q$. Write $f^*B_n=\OO(3n)\oplus D$, where $D=\ker p_n$ is
a sum of lines of degree at least $3n+1$. If $D$ has generic image of rank
three in $f^*Q$, determinants give $\deg_k Q\ge 3(3n+1)$.
Otherwise the image has rank two since the remaining line adds at
most one. At the generic point $\eta'$ of the cover, the kernel on
$D_{\eta'}$ has dimension $2^n-3$ over $K(t)$, the dimension of
the entire pulled-back kernel. Hence
\[
 \mathcal K_\xi\otimes_K K(t)\subseteq D_{\eta'}=\ker p_{n,\eta'}.
\]
For $x\in\mathcal K_\xi$, adjunction gives
$P_n(x)=p_{n,\eta'}(x\otimes 1)=0$. Thus $\mathcal K_\xi\subseteq\ker P_n$
inside $K^{2^n}$. Both have codimension three over $K$, so they coincide.
Since $\mathcal K$ and $\ker\alpha_n$ are saturated in $B_n$, they
also coincide. Surjectivity of $\alpha_n$ gives $Q\simeq Q_0$.
This proves the lower bound.
\end{proof}

The normalized strong slopes $3,4$ give $S_3(n)=9n+2$ for $n\ge2$,
whereas the ordinary slopes would give $21n/2$. In particular
$w_3(n)/(3n)\to3$, while the ordinary prediction is $7/2$. Since $\delta_n=0$, missing
sections cannot account for this discrepancy.

\smallskip\noindent\textit{A second calculation for the displayed map.}
One can check the cost of $P_n$ by multiplying polynomials. Put
$H=c^2-ct^2$, $J=ct^3+c^2t$. Applying $a-tb$ to the seven columns
gives $1,z,t^3,-t,-ct-t^3,H,-J$, whose $k$-span is
\[
 U=\spann_k\{1,t,t^3,z,ct,H,J\}\subset k'[t]_{\le3}.
\]
Then $P_nR_n=U^n$. To see that $U^2=k'[t]_{\le6}$, first note
that $1,t,t^2,t^3,t^4,t^6$ occur. Also $c=z-t^2$, $ct$, $ct^2$,
$c^2=H+ct^2$ and $c^2t^2=(ct)^2$ lie in $U^2$.
The sum and difference of $J$ and $tH$ yield $ct^3,c^2t$ since
$2$ is invertible. The remaining eight monomials follow from
\[
\begin{aligned}
 t^5&=t^3 z-ct^3, & ct^4&=(ct)t^3,\\
 c^2t^3&=st-(ct)H, & ct^5&=c^2t^3-t^3H,\\
 c^2t^4&=(ct)J-st^2, & ct^6&=t^3J-c^2t^4,\\
 c^2t^5&=sct-HJ, & c^2t^6&=J^2-2st^4-sct^2 .
\end{aligned}
\]
Multiplying by $1$ and $t^3$ now gives $U^n=k'[t]_{\le3n}$ for
$n\ge2$, of $k$-dimension $9n+3$. This calculation gives equality
for one map. The lower bound over all maps uses the kernel argument
in Proposition~\ref{prop:seven}.

\subsection*{Scope}
The thresholds in Theorem~\ref{thm:threshold} concern the specified
family. In general let $H_n=H^0(Y,\EE_n)$ and use $m_i(n)$ from
Proposition~\ref{prop:full}. Cancellation gives
\[
 m_i(n)-w_i(n)=\max_P\big\{
 \dim_k(PH_n/PR_n)-(\dim_k PH_n-m_i(n))\big\}.
\]
A quotient losing many sections may start far above the full-section
minimum. Finding sharper bounds for this difference without a
direct-sum presentation remains open here.

\endgroup

\section*{Research process and verification}\label{sec:methods}
\begingroup\small
\noindent\textbf{Origin.} Apollo Huang, the sole human contributor, chose the
questions and directed the revisions. The starting point was a study of
tensor growth in \href{https://github.com/constantterm/gln/tree/2e2c0bfdd88ec0fd0bc137d3b503558aeb2d7474/GaussianModel}{GaussianModel}
in \emph{constantterm/gln} (revision 2e2c0bfdd88e). The arguments
here are independent of that project's formal verification.

\smallskip\noindent\textbf{Mathematical development.}
Huang used GPT-6.3 Astra extensively to formulate results, develop
proofs and examples, search the literature, write and revise the text,
and produce Python checks. This included the comparison with strong
slopes, the reduction over arbitrary fields and the sparse presentations.

\par\clearpage
\noindent\textbf{Automated review and revision.}
Fable 5.2 supplied the initial reports and tests on line maps, inseparable
descent and missing sections. A question about the sparse family led to
work with GPT-6.3 Astra on its exact formula and thresholds. A later
report prompted the direct proof of Proposition~\ref{prop:missing}
and the example in Section~\ref{sec:seven}. OpenAI Codex (GPT-6 family)
assisted with the new proofs, tests, adversarial checks and editing.
A further report prompted clarification of the constant field in
Proposition~\ref{prop:missing} and the maps in Proposition~\ref{prop:seven}.

\smallskip\noindent\textbf{Limits and reproducibility.}
There has been no independent human peer review or formal verification.
The \href{https://github.com/apolloh0/projection-dimensions/tree/154836ae4c93ef2ee6657087af84cc9b59b3f501/checks/curves}{three programs for this paper} and their outputs are archived in
Apollo Huang, \emph{Finite calculations for projection dimensions of tensor powers
and the refined slope theorem}, v1.2.0 (Zenodo, 2027),
\href{https://doi.org/10.5281/zenodo.25871254}{10.5281/zenodo.25871254}.
Two programs test Sections~\ref{sec:two}--\ref{sec:elliptic}.
The third, \texttt{check\_curve\_revision.py}, tests nonreduced fibre growth,
sparse systems and the seven columns. The uniform bound and optimality
require the proofs.
\par\endgroup

\par\vfill
\noindent{\footnotesize\color{tone}This paper is licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}.\par}
\end{document}